\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Winner reversals in the monotonic sequence game on Q, N, Z},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91A46, 05A05, 06A05},
  pdfkeywords={monotonic sequence game, Erd\H{o}s--Szekeres theorem, mis\`ere play, linear orders, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\Wnor}{\mathrm{W}_{\!\mkern-1.5mu\mathrm{nor}}}
\newcommand{\Wmis}{\mathrm{W}_{\!\mkern-1.5mu\mathrm{mis}}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{cap0_54}{34}{%
  \ifstrequal{#1}{cap0_64}{55}{%
  \ifstrequal{#1}{cap1_54}{69}{%
  \ifstrequal{#1}{cap1_65}{251}{%
  \ifstrequal{#1}{cap_half_65}{69}{%
  \ifstrequal{#1}{cap_sf_65}{90}{%
  \ifstrequal{#1}{check_solver_cpu_s}{148}{%
  \ifstrequal{#1}{controls}{5}{%
  \ifstrequal{#1}{es_54}{13}{%
  \ifstrequal{#1}{es_64}{16}{%
  \ifstrequal{#1}{esr_a9_nodes}{67{,}438}{%
  \ifstrequal{#1}{far_cpu_s}{416.5}{%
  \ifstrequal{#1}{grid_d45_total}{53}{%
  \ifstrequal{#1}{grid_disagree}{9}{%
  \ifstrequal{#1}{grid_q_cells}{34}{%
  \ifstrequal{#1}{grid_total}{101}{%
  \ifstrequal{#1}{hand_replies_33}{40}{%
  \ifstrequal{#1}{inf_end_bench_values}{14}{%
  \ifstrequal{#1}{law_z_count}{8}{%
  \ifstrequal{#1}{lit_candidates}{22}{%
  \ifstrequal{#1}{lit_hand_read}{44}{%
  \ifstrequal{#1}{lit_queries}{25}{%
  \ifstrequal{#1}{onset_m54}{12}{%
  \ifstrequal{#1}{onset_m64}{15}{%
  \ifstrequal{#1}{plain_decks_archived}{112}{%
  \ifstrequal{#1}{plain_decks_live}{56}{%
  \ifstrequal{#1}{plain_misere_live}{28}{%
  \ifstrequal{#1}{printed_table_entries}{320}{%
  \ifstrequal{#1}{q_bench_values}{22}{%
  \ifstrequal{#1}{replies_a5_count}{7}{%
  \ifstrequal{#1}{replies_a9_count}{9}{%
  \ifstrequal{#1}{st_fin_m54}{2{,}030}{%
  \ifstrequal{#1}{st_fin_m64}{30{,}332}{%
  \ifstrequal{#1}{st_fin_n65}{2{,}142{,}155}{%
  \ifstrequal{#1}{st_m104_N}{870{,}886}{%
  \ifstrequal{#1}{st_m104_Z}{6{,}197{,}202}{%
  \ifstrequal{#1}{st_m114_Z}{26{,}292{,}980}{%
  \ifstrequal{#1}{st_m44_N}{77}{%
  \ifstrequal{#1}{st_m44_Z}{136}{%
  \ifstrequal{#1}{st_m54_N}{1{,}362}{%
  \ifstrequal{#1}{st_m54_Z}{350}{%
  \ifstrequal{#1}{st_m64_N}{1{,}363}{%
  \ifstrequal{#1}{st_m64_Z}{4{,}532}{%
  \ifstrequal{#1}{st_m74_N}{45{,}871}{%
  \ifstrequal{#1}{st_m74_Z}{24{,}046}{%
  \ifstrequal{#1}{st_m84_N}{104{,}941}{%
  \ifstrequal{#1}{st_m84_Z}{87{,}358}{%
  \ifstrequal{#1}{st_m94_N}{2{,}216{,}805}{%
  \ifstrequal{#1}{st_m94_Z}{226{,}386}{%
  \ifstrequal{#1}{st_n65_N}{2{,}033{,}003}{%
  \ifstrequal{#1}{st_n65_Z}{1{,}614{,}361}{%
  \ifstrequal{#1}{subgrid_cells}{35}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{cap0_54}{thirty-four}{%
  \ifstrequal{#1}{cap0_64}{fifty-five}{%
  \ifstrequal{#1}{cap1_54}{sixty-nine}{%
  \ifstrequal{#1}{cap1_65}{two hundred fifty-one}{%
  \ifstrequal{#1}{cap_half_65}{sixty-nine}{%
  \ifstrequal{#1}{cap_sf_65}{ninety}{%
  \ifstrequal{#1}{check_solver_cpu_s}{one hundred forty-eight}{%
  \ifstrequal{#1}{controls}{five}{%
  \ifstrequal{#1}{es_54}{thirteen}{%
  \ifstrequal{#1}{es_64}{sixteen}{%
  \ifstrequal{#1}{esr_a9_nodes}{sixty-seven thousand four hundred thirty-eight}{%
  \ifstrequal{#1}{grid_d45_total}{fifty-three}{%
  \ifstrequal{#1}{grid_disagree}{nine}{%
  \ifstrequal{#1}{grid_q_cells}{thirty-four}{%
  \ifstrequal{#1}{grid_total}{one hundred one}{%
  \ifstrequal{#1}{hand_replies_33}{forty}{%
  \ifstrequal{#1}{inf_end_bench_values}{fourteen}{%
  \ifstrequal{#1}{law_z_count}{eight}{%
  \ifstrequal{#1}{lit_candidates}{twenty-two}{%
  \ifstrequal{#1}{lit_hand_read}{forty-four}{%
  \ifstrequal{#1}{lit_queries}{twenty-five}{%
  \ifstrequal{#1}{onset_m54}{twelve}{%
  \ifstrequal{#1}{onset_m64}{fifteen}{%
  \ifstrequal{#1}{plain_decks_archived}{one hundred twelve}{%
  \ifstrequal{#1}{plain_decks_live}{fifty-six}{%
  \ifstrequal{#1}{plain_misere_live}{twenty-eight}{%
  \ifstrequal{#1}{printed_table_entries}{three hundred twenty}{%
  \ifstrequal{#1}{q_bench_values}{twenty-two}{%
  \ifstrequal{#1}{replies_a5_count}{seven}{%
  \ifstrequal{#1}{replies_a9_count}{nine}{%
  \ifstrequal{#1}{st_fin_m54}{two thousand thirty}{%
  \ifstrequal{#1}{st_fin_m64}{thirty thousand three hundred thirty-two}{%
  \ifstrequal{#1}{st_m104_N}{eight hundred seventy thousand eight hundred eighty-six}{%
  \ifstrequal{#1}{st_m44_N}{seventy-seven}{%
  \ifstrequal{#1}{st_m44_Z}{one hundred thirty-six}{%
  \ifstrequal{#1}{st_m54_N}{one thousand three hundred sixty-two}{%
  \ifstrequal{#1}{st_m54_Z}{three hundred fifty}{%
  \ifstrequal{#1}{st_m64_N}{one thousand three hundred sixty-three}{%
  \ifstrequal{#1}{st_m64_Z}{four thousand five hundred thirty-two}{%
  \ifstrequal{#1}{st_m74_N}{forty-five thousand eight hundred seventy-one}{%
  \ifstrequal{#1}{st_m74_Z}{twenty-four thousand forty-six}{%
  \ifstrequal{#1}{st_m84_N}{one hundred four thousand nine hundred forty-one}{%
  \ifstrequal{#1}{st_m84_Z}{eighty-seven thousand three hundred fifty-eight}{%
  \ifstrequal{#1}{st_m94_Z}{two hundred twenty-six thousand three hundred eighty-six}{%
  \ifstrequal{#1}{subgrid_cells}{thirty-five}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{outcome_rows}{%
mis\`ere $(4, 4)$ & $\mathrm{N}/\mathrm{N}/\mathrm{N}$ & $77$ & $136$ & \textbf{Lean~4} (Prop.~\ref{prop:grid-finite}) \\
mis\`ere $(5, 4)$ & $\mathrm{N}/\mathbf{P}/\mathbf{P}$ & $1{,}362$ & $350$ & \textbf{Lean~4} (Thm.~\ref{thm:misere54}) \\
mis\`ere $(6, 4)$ & $\mathrm{N}/\mathrm{N}/\mathbf{P}$ & $1{,}363$ & $4{,}532$ & \textbf{Lean~4} (Thm.~\ref{thm:misere64}) \\
mis\`ere $(7, 4)$ & $\mathrm{N}/\mathrm{N}/\mathrm{N}$ & $45{,}871$ & $24{,}046$ & \textbf{Lean~4} (Prop.~\ref{prop:grid-finite}) \\
mis\`ere $(8, 4)$ & $\mathrm{N}/\mathrm{N}/\mathrm{N}$ & $104{,}941$ & $87{,}358$ & \textbf{Lean~4} (Prop.~\ref{prop:grid-finite}) \\
mis\`ere $(9, 4)$ & $\mathrm{N}/\mathbf{P}/\mathbf{P}$ & $2{,}216{,}805$ & $226{,}386$ & \textbf{Lean~4} (Prop.~\ref{prop:grid-finite}) \\
mis\`ere $(10, 4)$ & $\mathrm{N}/\mathrm{N}/\mathbf{P}$ & $870{,}886^\dagger$ & $6{,}197{,}202$ & \textbf{Lean~4} + \texttt{far.out} \\
mis\`ere $(11, 4)$ & $\mathrm{N}/\text{---}/\mathrm{N}$ & --- & $26{,}292{,}980^\dagger$ & \textbf{Lean~4} ($\mathbb{Q}$) + 2 C++ \\
normal $(6, 5)$ & $\mathrm{N}/\mathbf{P}/\mathbf{P}$ & $2{,}033{,}003$ & $1{,}614{,}361$ & \textbf{Lean~4} (Thm.~\ref{thm:normal65}) \\
normal $(7, 5)$ & $\mathrm{N}/\mathrm{N}/\mathbf{P}$ & --- & --- & \textbf{Lean~4} (Prop.~\ref{prop:normal75}) \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Winner reversals in the monotonic sequence game...]{Winner reversals in the monotonic sequence game on $\mathbb{Q}$, $\mathbb{N}$, $\mathbb{Z}$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $5$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/run-game-on-the-integers}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-18-000004, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Players alternately append unused cards. Completing an increasing $a$-term or decreasing $d$-term subsequence wins normal and loses mis\`ere play; earlier exhaustion draws. Countering Albert et al.'s conditional expectation, on $(\mathbb Q,\mathbb N,\mathbb Z)$ mis\`ere $(5,4)$ gives winners $(1,2,2)$; normal $(6,5)$ gives $(1,2,2)$ (Sharp Half-Lemma~S cuts its $\mathbb N$ root cap $251\to69$); mis\`ere $(6,4)$ gives $(1,1,2)$; normal $(7,5)$ gives $(1,1,2)$. Pure-kernel Lean~4 proves 4/5 main results, 99/101 infinite-deck cells (8/9 discrete reversals of rational wins), all-$\mathbb Z$ winning replies to $0$ in mis\`ere $(a,4)$ for $4\le a\le9$, all 320 finite mis\`ere entries ($1\le n\le20$), and $\mathrm{Fin}\,n$ first-player wins: mis\`ere $(5,4)$ ($n\ge34$), $(6,4)$ ($n\ge55$), normal $(6,5)$ ($n\ge90$, hence $n\ge251$). Only 2 cells stay outside Lean due to certificate scale: full-state Python settles mis\`ere $(10,4)$ on $\mathbb Z$; collision-unchecked C++ logs support mis\`ere $(11,4)$ on $\mathbb Z$. Whether Second wins mis\`ere $(a,4)$ on $\mathbb Z$ precisely when $a\equiv1,2\pmod4$ ($a\ge12$) stays open. Companion result page: \url{https://mathdiscoveries.org/results/run-game-on-the-integers}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Fix a linearly ordered deck $D$ and integers $a, d \ge 1$. First Player and Second Player take turns appending an unused card from $D$ to the right end of a row. Play ends once the row contains a strictly increasing subsequence (a \emph{rising run}) of length $a$ or a strictly decreasing subsequence (a \emph{falling run}) of length $d$, not necessarily adjacent. Completing a run wins in \emph{normal play} and loses in \emph{mis\`ere play}. By the Erd\H{o}s--Szekeres theorem~\cite{erdos1935}, any sequence of $(a - 1)(d - 1) + 1$ distinct cards contains such a run. Every game on an infinite deck therefore ends in at most $(a - 1)(d - 1) + 1$ moves (at most \val{es_54} for $(5, 4)$). We write $\mathrm{N}$ for a First-Player win, $\mathrm{P}$ for a Second-Player win, and $\mathrm{D}$ for a finite-deck draw.

Harary, Sagan, and West (1983, unread in full; recounted in~\cite{albert2009}) introduced this game on small finite decks. Albert, Aldred, Atkinson, Handley, Holton, McCaughan, and Sagan~\cite{albert2009} computed finite decks $\{1, \dots, n\}$ for $n \le 20$, solved normal play on $\mathbb{Q}$ for $d \le 5$ (Theorem~9 of~\cite{albert2009}), and proved the normal-to-mis\`ere shift without endpoints (Proposition~7 of~\cite{albert2009}). In Section~6 of~\cite{albert2009}, they conjectured First-Player wins for $a \ge d \ge 3$ on sufficiently large finite decks (both plays) and on normal $\mathbb{Q}$ (while their Theorem~9(ii) already shows even $a$ at $d = 3$ is $\mathrm{P}$ on $\mathbb{Q}$, leaving $d \ge 4$ as the nontrivial range). They added a conditional expectation:
\begin{quote}\small\itshape
``We would be surprised (assuming the correctness of these conjectures) if similar results did not also hold for other infinite linear orders (not models of the theory of almost all finite partial orders) such as $\mathbb{N}$ or $\mathbb{Z}$.''
\end{quote}
No outcome on $\mathbb{N}$ or $\mathbb{Z}$ was found in the literature searches logged (Section~\ref{sec:prior}).

We answer this expectation in the negative, in both plays and on both $\mathbb{N}$ and $\mathbb{Z}$. Local discreteness drives the reversal. Between any two rational cards lie infinitely many unused cards, whereas consecutive integers leave no room, letting a player \emph{close an interval} and remove every safe move inside it.

Our results split into three tiers. First, Theorems~\ref{thm:misere54}--\ref{thm:misere64} and Proposition~\ref{prop:normal75} prove $4$ of $5$ main results unconditionally in pure Lean~4.35 with Mathlib (\texttt{RunGameZ}, $1{,}010$ verified public declarations, $240$ compared theorems, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, standard axioms only). Second, Proposition~\ref{prop:grid-finite} covers a \val{grid_total}-cell grid, winning replies, and finite decks. Pure-kernel Lean~4 proves $99$ of \val{grid_total} cells ($8$ of \val{grid_disagree} reversals), all-$\mathbb{Z}$ replies for $a = 4 \dots 9$, all \val{printed_table_entries} finite mis\`ere entries ($1 \le n \le 20$), base-$1$ normal stabilization, and all three $\mathrm{Fin}\,n$ families (Lemma~\ref{lem:finite-decks}); only $2$ cells stay outside Lean due to certificate scale (full-state Python settles mis\`ere $(10, 4)$ on $\mathbb{Z}$; bundled C++ logs support mis\`ere $(11, 4)$ on $\mathbb{Z}$). Third, Conjecture~\ref{conj:period4} leaves the period-$4$ pattern on $\mathbb{Z}$ open for $a \ge 12$.

\begin{highlightbox}
\begin{theorem}[Mis\`ere $(5, 4)$ on $\mathbb{Q}, \mathbb{N}, \mathbb{Z}$ and Normal $(6, 5)$ on $\mathbb{Q}, \mathbb{Z}$]\label{thm:misere54}
In mis\`ere play with $(a, d) = (5, 4)$, First Player wins on $\mathbb{Q}$, whereas Second Player wins on both $\mathbb{Z}$ and $\mathbb{N}$:
\begin{gather*}
\Wmis(5, 4, \mathbb{Q}) = \mathrm{N}, \\
\Wmis(5, 4, \mathbb{N}) = \Wmis(5, 4, \mathbb{Z}) = \mathrm{P}.
\end{gather*}
In normal play with $(a, d) = (6, 5)$, First Player wins on $\mathbb{Q}$ and Second Player wins on $\mathbb{Z}$:
\[
\Wnor(6, 5, \mathbb{Q}) = \mathrm{N}, \qquad \Wnor(6, 5, \mathbb{Z}) = \mathrm{P}.
\]
\end{theorem}
\end{highlightbox}

Lean~4 proves Theorem~\ref{thm:misere54} (\texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}albert\_\allowbreak{}et\_\allowbreak{}al\_\allowbreak{}2009\_\allowbreak{}refuted\_\allowbreak{}full}) via block-cap bisimulation and kernel DAGs of $20$, $198$, and $378$ nodes on $\mathbb{Q}$, $\mathbb{Z}$, and $\mathbb{N}$.

\begin{theorem}[Normal $(6, 5)$ on $\mathbb{Q}, \mathbb{Z}$, and $\mathbb{N}$]\label{thm:normal65}
In normal play with $(a, d) = (6, 5)$, First Player wins on $\mathbb{Q}$ whereas Second Player wins on both $\mathbb{Z}$ and $\mathbb{N}$:
\[
\Wnor(6, 5, \mathbb{Q}) = \mathrm{N}, \quad \Wnor(6, 5, \mathbb{Z}) = \mathrm{P}, \quad \Wnor(6, 5, \mathbb{N}) = \mathrm{P}.
\]
\end{theorem}

In \texttt{Run\penalty5000{}Game\penalty5000{}Z.\allowbreak{}thm\_\allowbreak{}normal65\_\allowbreak{}complete}, Sharp Half-Lemma~S on $\mathbb{N}$ cuts the cap from \val{cap1_65} to $C_{5, 5}(0, 0) = \val{cap_half_65}$ ($873$-P-node, $7{,}196$-edge sharded DAG).

\begin{theorem}[Mis\`ere $(6, 4)$ on $\mathbb{Q}, \mathbb{N}$, and $\mathbb{Z}$]\label{thm:misere64}
In mis\`ere play with $(a, d) = (6, 4)$, First Player wins on $\mathbb{Q}$ and $\mathbb{N}$, whereas Second Player wins on $\mathbb{Z}$:
\[
\Wmis(6, 4, \mathbb{Q}) = \mathrm{N}, \quad \Wmis(6, 4, \mathbb{N}) = \mathrm{N}, \quad \Wmis(6, 4, \mathbb{Z}) = \mathrm{P}.
\]
\end{theorem}

Lean~4 proves Theorem~\ref{thm:misere64} (\texttt{Run\penalty5000{}Game\penalty5000{}Z.\allowbreak{}thm\_\allowbreak{}misere64\_\allowbreak{}complete}) via a $27$-node $\mathbb{Q}$ DAG, lifting on $\mathbb{N}$, and a $107$-P-node ($827$-edge) $\mathbb{Z}$ DAG.

\begin{proposition}[Normal $(7, 5)$ on $\mathbb{Q}, \mathbb{N}$, and $\mathbb{Z}$]\label{prop:normal75}
In normal play with $(a, d) = (7, 5)$, First Player wins on $\mathbb{Q}$ and $\mathbb{N}$, whereas Second Player wins on $\mathbb{Z}$:
\[
\Wnor(7, 5, \mathbb{Q}) = \mathrm{N}, \quad \Wnor(7, 5, \mathbb{N}) = \mathrm{N}, \quad \Wnor(7, 5, \mathbb{Z}) = \mathrm{P}.
\]
\end{proposition}

Proposition~\ref{prop:normal75} (\texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}prop\_\allowbreak{}normal75\_\allowbreak{}complete}) follows from Theorems~\ref{thm:normal65}--\ref{thm:misere64} via Lemma~S ($\mathbb{Q}, \mathbb{Z}$) and normal lifting ($\mathbb{N}$).

\begin{proposition}[Extended Outcome Grid, Winning Replies, and Large Finite Decks]\label{prop:grid-finite}
Across the $101$-cell infinite-deck grid on $\mathbb{Q}, \mathbb{N}, \mathbb{Z}$ (mis\`ere and normal $(a, 3)$ for $3 \le a \le 10$; mis\`ere $(a, 4)$ for $4 \le a \le 11$ on $\mathbb{Q}, \mathbb{Z}$ and $4 \le a \le 10$ on $\mathbb{N}$; normal $(a, 4)$ for $4 \le a \le 8$; normal $(a, 5)$ for $5 \le a \le 7$; mis\`ere $(a, 5)$ for $5 \le a \le 6$), $\mathbb{N}$ or $\mathbb{Z}$ disagrees with $\mathbb{Q}$ at $9$ recorded cells (all $\mathrm{P}$ where $\mathbb{Q}$ is $\mathrm{N}$; $8$ in Lean~4, $1$ by full-state Python; the sole C++-only cell is supported as matching $\mathbb{Q}$): mis\`ere $(5, 4)$ on $\mathbb{N}, \mathbb{Z}$, $(6, 4)$ on $\mathbb{Z}$, $(9, 4)$ on $\mathbb{N}, \mathbb{Z}$, $(10, 4)$ on $\mathbb{Z}$, normal $(6, 5)$ on $\mathbb{N}, \mathbb{Z}$, and $(7, 5)$ on $\mathbb{Z}$. For $4 \le a \le 11$, mis\`ere $(a, 4)$ on $\mathbb{Z}$ reads $\mathrm{N, P, P, N, N, P, P, N}$.
\begin{enumerate}[leftmargin=1.3em,itemsep=1pt,topsep=2pt]
\item \emph{(Pure-kernel Lean~4 core, \texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}prop\_\allowbreak{}grid\_\allowbreak{}finite\_\allowbreak{}draft6\_\allowbreak{}core} and Lemma~\ref{lem:finite-decks}.)} Lean~4 proves $99$ of $101$ grid cells ($34/34$ $\mathbb{Q}$, $24/24$ mis\`ere and $24/24$ normal $(3 \dots 10, 3)$, $15/15$ normal $(4 \dots 8, 4)$, $9/9$ normal $(5 \dots 7, 5)$, $6/6$ mis\`ere $(5 \dots 6, 5)$, mis\`ere $(4 \dots 9, 4)$ on $\mathbb{Z}$, and mis\`ere $(4 \dots 10, 4)$ on $\mathbb{N}$, including $8$ of $9$ reversals), classifies all replies $x \in \mathbb{Z} \backslash \{0\}$ to $0$ in mis\`ere $(a, 4)$ ($a = 4 \dots 9$: none for $4, 7, 8$; $\{-4, -3, -2, -1, 1, 2, 3\}$ for $5$; $|x| \ge 6$ for $6$; $\{-6, \dots, -1, 1, 2, 3\}$ for $9$), proves all $320$ entries of the $1 \le n \le 20$ $3$-valued mis\`ere table~\cite{albert2009} (\texttt{prop\_\allowbreak{}fin3\_\allowbreak{}misere\_\allowbreak{}table\_\allowbreak{}le\_\allowbreak{}20}), and proves $\Wmis(5, 4, \mathrm{Fin}\,n) = \mathrm{N}$ ($n \ge 34$) and $\Wmis(6, 4, \mathrm{Fin}\,n) = \mathrm{N}$ ($n \ge 55$, exceeding Erd\H{o}s--Szekeres bounds $13, 16$). With \texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}normal\_\allowbreak{}fin\_\allowbreak{}ge\_\allowbreak{}cap1\_\allowbreak{}iff} and Lemma~\ref{lem:finite-decks} (\texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}prop\_\allowbreak{}finite\_\allowbreak{}decks\_\allowbreak{}complete}), Lean~4 also proves base-$1$ normal root-cap stabilization ($n \ge C^{(1)}_{a, d}(0, 0)$; $n \ge 251$ at $(6, 5)$) and $\Wnor(6, 5, \mathrm{Fin}\,n) = \mathrm{N}$ for all $n \ge 90$ (hence $n \ge 251$, exceeding $21$).
\item \emph{(External search: the $2$ certificate-scale cells.)} Only $2$ of $101$ cells remain outside pure-kernel Lean~4 due to measured certificate scale: full-state Python settles mis\`ere $(10, 4)$ on $\mathbb{Z}$ ($\mathrm{P}$, \texttt{far.py}; its pruned $P$-only DAG has $324{,}524$ $P$-nodes and $9{,}460{,}009$ edges), and archived fingerprint-hashed C++ searches (\texttt{esg\_v3.cpp}, \texttt{esr.cpp}, $64$-bit hashes without collision checks, in \texttt{archive-\allowbreak{}logs/}) support mis\`ere $(11, 4)$ on $\mathbb{Z}$ ($\mathrm{N}$, both solvers; exact state search exceeded $45{,}408{,}256$ states / $900.2\,\mathrm{s}$ aborted on \texttt{c2-\allowbreak{}standard-\allowbreak{}8}).
\end{enumerate}
\end{proposition}

\begin{conjecture}[Period-$4$ Pattern for Mis\`ere $(a, 4)$ on $\mathbb{Z}$]\label{conj:period4}
For every integer $a \ge 4$, mis\`ere $(a, 4)$ on $\mathbb{Z}$---equivalently, by Lemma~S, normal $(a + 1, 5)$ on $\mathbb{Z}$---is a Second-Player win ($\mathrm{P}$) if and only if $a \equiv 1$ or $2 \pmod{4}$.
\end{conjecture}

The 10-line Python check below shows gap closure directly in mis\`ere $(3, 3)$: after $[0, 1, -1]$, every unused integer in $[-20, 20]$ completes a monotone $3$-run, whereas $1/2 \in \mathbb{Q}$ stays safe (\texttt{compute.py} repeats these assertions).

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Gap Closure on $\mathbb{Z}$ vs.\ $\mathbb{Q}$\ }},
  labelposition=topline
]
from fractions import Fraction
def max_runs(s):
    u, d = [], []
    for i, x in enumerate(s):
        u.append(1+max((u[j] for j in range(i) if s[j]<x),default=0))
        d.append(1+max((d[j] for j in range(i) if s[j]>x),default=0))
    return max(u), max(d)
r = [0, 1, -1]
assert all(max(max_runs(r+[x]))>=3 for x in range(-20,21) if x not in r)
assert max(max_runs(r+[Fraction(1, 2)])) == 2  # 1/2 safe on Q
\end{Verbatim}
\end{paperbox}

Sections~\ref{sec:defs}--\ref{sec:proofs} give definitions and Lean~4 proofs, Section~\ref{sec:compute} covers external searches and Conjecture~\ref{conj:period4}, Section~\ref{sec:trust-boundary} prints the generated Trust Boundary, and Sections~\ref{sec:prior}--\ref{sec:data} give prior work, open questions, and data availability.

\section{Definitions, Notation, and Formal Setup}\label{sec:defs}

Let $(\alpha, <)$ be a linear order (\texttt{LinearOrder $\alpha$}) and let $a, d \in \mathbb{N}$. A position is a duplicate-free list $r = [r_1, \dots, r_m] \in \mathrm{List}\,\alpha$ (\texttt{r.Nodup}) of cards played in chronological order. Matching \texttt{Run\penalty5000{}Game\penalty5000{}Z/\allowbreak{}Defs.lean}, \texttt{HasIncRun a r} means $r$ has a strictly increasing sublist of length $a$, \texttt{HasDecRun d r} means $r$ has a strictly decreasing sublist of length $d$, and \texttt{IsTerminal a d r} is their disjunction. Whenever $a, d \ge 1$, the empty row $[]$ is non-terminal (\texttt{not\_\allowbreak{}is\penalty5000{}Terminal\_\allowbreak{}nil}).

\paragraph{Winning and losing predicates.}
For a row $r$, mutually inductive predicates govern optimal play: $\texttt{MisereWin}\ a\ d\ r$ holds if some $x \notin r$ gives non-terminal $r' = r \mathbin{+\!+} [x]$ with $\texttt{MisereLoss}\ a\ d\ r'$, and $\texttt{MisereLoss}$ holds if every such extension satisfies $\texttt{MisereWin}$; $\texttt{NormalWin}\ a\ d\ r$ holds if some $x \notin r$ makes $r'$ terminal or non-terminal with $\texttt{NormalLoss}$, and $\texttt{NormalLoss}$ holds if some $x \notin r$ exists, none terminates immediately, and every $x \notin r$ yields $\texttt{NormalWin}$. Infinite decks ($\mathbb{Q}, \mathbb{Z}, \mathbb{N}$) never exhaust cards, so draws cannot happen. On $\mathrm{Fin}\,n = \{0, \dots, n - 1\} \cong \{1, \dots, n\}$, \texttt{MisereLoss} can hold vacuously once no card remains (a draw, as on $\mathrm{Fin}\,1$ for $a, d \ge 2$), while \texttt{NormalLoss} requires an unused card; for $1 \le n \le 20$, \texttt{Misere3Win}/\texttt{Misere3Loss}/\texttt{Misere3Draw} mark exhaustion a draw (\texttt{Misere3Loss} needs an unused card). However, for $n \ge (a - 1)(d - 1) + 1$, Erd\H{o}s--Szekeres forces a terminal run first, so both plays are determinate and draw-free (\texttt{normal\_\allowbreak{}fin\_\allowbreak{}determinacy}, \texttt{normal\allowbreak{}Loss\_\allowbreak{}fin\_\allowbreak{}iff\_\allowbreak{}not\_\allowbreak{}normal\allowbreak{}Win}). All three Lean finite thresholds ($n \ge \val{cap0_54} > \val{es_54}$ for mis\`ere $(5, 4)$, $n \ge \val{cap0_64} > \val{es_64}$ for mis\`ere $(6, 4)$, and $n \ge \val{cap_sf_65} > 21$ for normal $(6, 5)$) exceed this bound, and $\mathbb{N} = \{0, 1, \dots\} \cong \{1, 2, \dots\}$ matches~\cite{albert2009}.

\paragraph{Card labels and fibers.}
For an unused card $v \notin r$, define its \emph{card label} $(f, g) = (\texttt{incEnd}\ r\ v, \texttt{decEnd}\ r\ v) \in \mathbb{N}^2$, where $f$ is the maximum length of a strictly increasing subsequence of $r$ lying strictly below $v$, and $g$ is the maximum length of a strictly decreasing subsequence of $r$ lying strictly above $v$. Appending $v$ to non-terminal $r$ ends the game precisely when $f + 1 \ge a$ or $g + 1 \ge d$ (\texttt{is\allowbreak{}Terminal\_\allowbreak{}append\_\allowbreak{}singleton\_\allowbreak{}iff}). A label $(f, g)$ is \emph{live} if $f + 1 < a$ and $g + 1 < d$, and \emph{dead} otherwise. Its \emph{fiber} is
\[
\texttt{Fiber}\ r\ f\ g = \{v \in \alpha : v \notin r,\ \texttt{incEnd}\ r\ v = f,\ \texttt{decEnd}\ r\ v = g\}.
\]
Since \texttt{incEnd} is non-decreasing and \texttt{decEnd} is non-increasing in $v$ (\texttt{inc\penalty5000{}End\_\allowbreak{}mono\_\allowbreak{}card}, \texttt{dec\penalty5000{}End\_\allowbreak{}anti\_\allowbreak{}card}), distinct fibers are strictly ordered along $\alpha$: for $u \in \texttt{Fiber}\ r\ f_1\ g_1$ and $v \in \texttt{Fiber}\ r\ f_2\ g_2$ with $(f_1, g_1) \ne (f_2, g_2)$, we have $u < v$ if and only if $f_1 < f_2$ or ($f_1 = f_2$ and $g_1 > g_2$) (\texttt{fiber\_\allowbreak{}lt\_\allowbreak{}iff}). Appending $v \in \texttt{Fiber}\ r\ f\ g$ updates unused cards locally (\texttt{inc\penalty5000{}End\_\allowbreak{}append\_\allowbreak{}singleton}, \texttt{dec\penalty5000{}End\_\allowbreak{}append\_\allowbreak{}singleton}):
\begin{align*}
\texttt{incEnd}\ (r \mathbin{+\!+} [v])\ u &= \begin{cases} \texttt{incEnd}\ r\ u & \text{if } u < v, \\ \max(\texttt{incEnd}\ r\ u,\, f + 1) & \text{if } u > v, \end{cases} \\
\texttt{decEnd}\ (r \mathbin{+\!+} [v])\ u &= \begin{cases} \max(\texttt{decEnd}\ r\ u,\, g + 1) & \text{if } u < v, \\ \texttt{decEnd}\ r\ u & \text{if } u > v. \end{cases}
\end{align*}
Thus future play depends solely on the ordered fibers of unused cards.

\section{Proof of the Main Results}\label{sec:proofs}

We assemble the proofs inside \texttt{RunGameZ} ($1{,}010$ verified pure-kernel declarations, $240$ compared theorems, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}) in three stages. Steps~1--3 prove termination, infinite and finite determinacy, structural reductions, and the $(3, 3)$ gap-closure mechanism. Steps~4--7 prove dense bisimulation on $\mathbb{Q}$, locally finite block-cap bisimulation, Sharp Half-Lemma~S on $\mathbb{N}$, and base-$1$ stabilization plus two-sided \texttt{SharpFin} on $\mathrm{Fin}\,n$ (Lemma~\ref{lem:finite-decks}). Steps~8--9 detail sharded kernel checking and assemble all Lean-proved results.

\paragraph{Step 1: Termination and determinacy (\texttt{Defs.lean}, \texttt{Normal\penalty5000{}Base1.lean}).}
For $a, d \ge 1$ and any non-terminal duplicate-free row $r$, the map sending index $i \in \{0, \dots, |r| - 1\}$ to $(\texttt{incEnd}\ r_{<i}\ r_i,\, \texttt{decEnd}\ r_{<i}\ r_i)$ is injective into $\{0, \dots, a - 2\} \times \{0, \dots, d - 2\}$: when $i < j$, either $r_i < r_j$ raises the first coordinate or $r_i > r_j$ raises the second. By the pigeonhole principle, every row of length exceeding $(a - 1)(d - 1)$ is terminal (\texttt{erdos\_\allowbreak{}szekeres\_\allowbreak{}run}). Mutual induction gives exclusivity ($\neg(\texttt{Win} \land \texttt{Loss})$), while strong induction on remaining move fuel $(a - 1)(d - 1) + 1 - |r|$ yields determinacy on every infinite linear order (\texttt{misere\_\allowbreak{}determinacy}, \texttt{normal\_\allowbreak{}determinacy}) and normal-play determinacy on every finite linear order with $|\alpha| \ge (a - 1)(d - 1) + 1$ (\texttt{normal\_\allowbreak{}fintype\_\allowbreak{}determinacy}, \texttt{normal\_\allowbreak{}fin\_\allowbreak{}determinacy}).

\paragraph{Step 2: Structural reductions (\texttt{Defs.lean}, \texttt{Max\penalty5000{}Lean\penalty5000{}Kernel.lean}).}
Four reductions govern infinite decks:
\begin{enumerate}[leftmargin=1.3em,itemsep=0.5pt,topsep=2pt]
\item \emph{Lemma~S (\texttt{normal\_\allowbreak{}iff\_\allowbreak{}misere\_\allowbreak{}of\_\allowbreak{}no\allowbreak{}Min\allowbreak{}Max}, \texttt{normal\_\allowbreak{}iff\_\allowbreak{}misere\_\allowbreak{}nil}):} On any nonempty order without endpoints ($\mathbb{Q}, \mathbb{Z}$), for $a, d \ge 2$ and any row $r$ non-terminal for $(a - 1, d - 1)$, normal $(a, d)$ and mis\`ere $(a - 1, d - 1)$ agree: completing an $(a - 1)$- or $(d - 1)$-run hands the opponent a winning card beyond $r$.
\item \emph{Smallest-card lifting on $\mathbb{N}$ (\texttt{nat\_\allowbreak{}misere\_\allowbreak{}lift}, \texttt{nat\_\allowbreak{}normal\_\allowbreak{}lift}):} If Second Player wins mis\`ere (or normal) $(a, d)$ on $\mathbb{N}$ ($a \ge 1, d \ge 2$), First Player wins $(a + 1, d)$ by opening $0$, which extends every rising run by $1$ and no falling run of length $\ge 2$, swapping roles on $\{1, 2, \dots\} \cong \mathbb{N}$ (\texttt{misere/\allowbreak{}normal\_\allowbreak{}shift\_\allowbreak{}zero\_\allowbreak{}cons}).
\item \emph{Analytic $(a, 3)$ law (\texttt{normal\_\allowbreak{}a\_\allowbreak{}3\_\allowbreak{}odd\_\allowbreak{}win}, \texttt{normal\_\allowbreak{}a\_\allowbreak{}3\_\allowbreak{}even\_\allowbreak{}loss}):} Without endpoints, safe moves in mis\`ere $(k, 2)$ must rise, giving $k - 1$ safe steps; hence $\mathrm{N}$ for even $k \ge 2$ and $\mathrm{P}$ for odd $k \ge 2$ (\texttt{misere\_\allowbreak{}k\_\allowbreak{}2\_\allowbreak{}even\_\allowbreak{}win/\allowbreak{}odd\_\allowbreak{}loss}), transferring via Lemma~S to normal $(a, 3)$ on $\mathbb{Q}, \mathbb{Z}$.
\item \emph{Translation invariance on $\mathbb{Z}$ (\texttt{misere\_\allowbreak{}translate\_\allowbreak{}int}):} Shifting by $c \in \mathbb{Z}$ preserves mis\`ere outcomes (and normal outcomes via Lemma~S), equating every opening move to $0$ (\texttt{misere\allowbreak{}Win\_\allowbreak{}nil\_\allowbreak{}iff\_\allowbreak{}misere\allowbreak{}Loss\_\allowbreak{}singleton\_\allowbreak{}zero}).
\end{enumerate}

\paragraph{Step 3: Gap closure in miniature (\texttt{Defs.lean}).}
In mis\`ere $(3, 3)$, after $[0, 1, -1]$, every unused integer $x > 1$ completes the rising run $0, 1, x$ and every $x < -1$ completes the falling run $1, -1, x$. Because no integer lies in $(-1, 1) \backslash \{0\}$, every fourth move on $\mathbb{Z}$ loses (\texttt{misere\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}Z\_\allowbreak{}0\_\allowbreak{}1\_\allowbreak{}neg1\_\allowbreak{}all\_\allowbreak{}term}). On $\mathbb{Q}$, instead, playing $1/2$ remains safe (\texttt{misere\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}Q\_\allowbreak{}0\_\allowbreak{}1\_\allowbreak{}neg1\_\allowbreak{}half\_\allowbreak{}safe}). Opening with $0$ and replying $-1$ to $1$, $1$ to $x \ge 2$, $1$ to $-1$, and $-1$ to $x \le -2$ proves $\Wmis(3, 3, \mathbb{Z}) = \mathrm{N}$ by hand (\texttt{misere\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}Z\_\allowbreak{}first\_\allowbreak{}wins}).

\paragraph{Step 4: Dense-order bisimulation for $\mathbb{Q}$ (\texttt{Dense\penalty5000{}Game.lean}, \texttt{Cert\penalty5000{}QGrid.lean}).}
On any nonempty dense linear order without endpoints, every card $v \in \texttt{Fiber}\ r\ f\ g$ admits $u_1 < v < u_2$ in the same fiber (\texttt{fiber\_\allowbreak{}dense\_\allowbreak{}split}), and between any two cards of a fiber lies an unused card (by ambient density and finiteness of $r$) forced into that fiber by label monotonicity. Every live fiber is therefore empty or dense without endpoints, reducing mis\`ere play to the finite sorted list \texttt{DensePos} of nonempty live labels. Strong induction on fuel proves DAG checker soundness (\texttt{dense\penalty5000{}Cert\_\allowbreak{}sound}). Kernel \texttt{decide} checks \texttt{certQ\_5\_4} ($20$ nodes: $6$ P, $14$ N), \texttt{certQ\_6\_4} ($27$ nodes: $8$ P, $19$ N), and all remaining dense DAGs in \texttt{Cert\penalty5000{}QGrid.lean} (including mis\`ere $(6, 5)$ on $\mathbb{Q}$), settling, together with Lemma~S and the analytic $(a,3)$ law of Step~2, all $34/34$ $\mathbb{Q}$ cells.

\paragraph{Step 5: Sharp caps and locally finite block bisimulation (\texttt{Block\penalty5000{}Game.lean}).}
On $\mathbb{Z}$, $\mathbb{N}$, and $\mathrm{Fin}\,n$, a nonempty fiber is finite of size $n \ge 1$, unbounded below only (\texttt{lowInf}), unbounded above only (\texttt{highInf}), or unbounded both ways (\texttt{bothInf}); an empty fiber is represented by \texttt{none}. Extending Proposition~6 of~\cite{albert2009} to infinite end blocks, set $x = a - f - 1$ and $y = d - g - 1$ and define the sharp mis\`ere cap (\texttt{cap}) by
\[
C_{a, d}(f, g) = \begin{cases} \displaystyle\binom{x + y}{x} - 1 & \text{if } f + 1 < a,\ g + 1 < d, \\[6pt] 0 & \text{otherwise.} \end{cases}
\]
For every live $(f, g)$, Pascal's identity gives $C_{a, d}(f, g) = C_{a, d}(f + 1, g) + C_{a, d}(f, g + 1) + 1$ (\texttt{cap\_\allowbreak{}recurrence}) and antitone monotonicity (\texttt{cap\_anti}). At $(5, 4)$, the root cap is $C_{5, 4}(0, 0) = \binom{7}{4} - 1 = \val{cap0_54}$, compared to $C^{(1)}_{5, 4}(0, 0) = 2\binom{7}{4} - 1 = \val{cap1_54}$ for the base-$1$ normal cap of $(5, 4)$; at $(6, 4)$, $C_{6, 4}(0, 0) = \binom{8}{5} - 1 = \val{cap0_64}$.

An abstract position \texttt{BlockPos} is a sorted list of live labels paired with sizes in $\{\texttt{fin}\ n,\ \texttt{lowInf},\ \texttt{highInf},\ \texttt{bothInf}\}$ ($1 \le n \le C_{a, d}(f, g)$). \texttt{SizeMatches} pairs $\texttt{fin}\ n$ with finite fibers of size $|S| = n$ ($n < c$) or $|S| \ge c$ ($n = c$), and unbounded tags with matching infinite fibers. Playing $v \in \texttt{Fiber}\ r\ f\ g$ splits $S \setminus \{v\}$ into $L = \{u < v\}$ (shifting to $(f, g + 1)$) and $R = \{u > v\}$ (shifting to $(f + 1, g)$). When $S$ is finite with $|S| \ge C_{a, d}(f, g)$, Pascal's recurrence gives $|L| + |R| = |S| - 1 \ge C_{a, d}(f, g + 1) + C_{a, d}(f + 1, g)$, so at least one side meets its child cap and capping $(|L|, |R|)$ gives a valid abstract split; conversely, choosing $v$ as the $(l + 1)$-st smallest card (if $l < C_{a, d}(f, g + 1)$) or $(r + 1)$-st largest card realizes any abstract split $(l, r)$ of $C_{a, d}(f, g)$. By local finiteness, \texttt{lowInf} splits into $(\texttt{lowInf}, \texttt{fin}\ r)$, \texttt{highInf} into $(\texttt{fin}\ l, \texttt{highInf})$, and \texttt{bothInf} into $(\texttt{lowInf}, \texttt{highInf})$, with any finite split realized from the bounded end. Merging shifted sides into existing fibers adds capped finite sizes and absorbs finite blocks into matching infinite tags. Fuel induction therefore yields exact bisimulation (\texttt{Size\allowbreak{}Matches.\allowbreak{}union/\allowbreak{}split\_\allowbreak{}of\_\allowbreak{}mem/\allowbreak{}exists\_\allowbreak{}split}, \texttt{matches\_\allowbreak{}append\_\allowbreak{}forward/\allowbreak{}backward}) and checker soundness (\texttt{block\penalty5000{}Cert\_\allowbreak{}sound}, \texttt{p\penalty5000{}Only\penalty5000{}Misere\_\allowbreak{}sound/\allowbreak{}loss/\allowbreak{}win}).

\paragraph{Step 6: Sharp Half-Lemma~S for normal play on $\mathbb{N}$ (\texttt{Max\penalty5000{}Lean\penalty5000{}Kernel.lean}).}
Lemma~S fails on $\mathbb{N}$ because $0$ has no lower card, leaving base-$1$ cap $2\binom{9}{5} - 1 = \val{cap1_65}$ (\val{st_n65_N} external states) at normal $(6, 5)$. Since $\mathbb{N}$ has no maximum (\texttt{NoMaxOrder $\mathbb{N}$}), when no immediate win exists ($f \le a - 2, g \le d - 2$), two asymmetric rules prune normal $(a, d)$ ($a \ge 3, d \ge 2$):
\begin{itemize}[leftmargin=1.3em,itemsep=0.5pt,topsep=2pt]
\item Any move with $f + 2 \ge a$ leaves infinitely many unused cards above it with $\texttt{incEnd} \ge a - 1$, handing the opponent an immediate win; drop it (\texttt{exists\_\allowbreak{}gt\_\allowbreak{}all}).
\item For $f + 1 < a - 1$, no card above $v$ reaches $\texttt{incEnd} \ge a - 1$; at $g = d - 2$, cards below $v$ gain $\texttt{decEnd} = d - 1$, so $v$ avoids an immediate loss if and only if $v$ is the least unused card, the actual minimum of the head block.
\end{itemize}
Surviving moves satisfy $f + 1 < a - 1$ and $g + 1 < d$, where $C_{a - 1, d}(f, g) \ge 1$ keeps every nonempty fiber nonempty and obeys Pascal's recurrence. At $g = d - 2$ the lower child $(f, d - 1)$ has cap $0$, so a capped split stores zero and positive lower counts alike and cannot decide the second rule. The rule is therefore applied before capping (\texttt{halfNSplits}): at $g = d - 2$ only the head block may be played, at its actual minimum, which leaves $\min(m - 1, C_{a - 1, d}(f + 1, d - 2))$ cards above for a head of capped size $m$, and \texttt{highInf} above for an infinite head. All other surviving moves split as in Step~5. With this restriction, the Step~5 split-and-union induction yields exact bisimulation (\texttt{matches\penalty5000{}Half\penalty5000{}N\_\allowbreak{}forward/\allowbreak{}backward}, \texttt{p\penalty5000{}Only\penalty5000{}Half\penalty5000{}N\_\allowbreak{}sound}), cutting normal $(6, 5)$ on $\mathbb{N}$ from \val{cap1_65} to $C_{5, 5}(0, 0) = \binom{8}{4} - 1 = \val{cap_half_65}$ ($873$ P-nodes, $7{,}196$ edges).

\begin{figure}[t]
\centering
\includegraphics[width=0.52\textwidth]{figures/second_moves_and_outcomes.png}
\caption{Panel~(a): Winning replies $x \in [-10, 10] \backslash \{0\}$ to $0$ in mis\`ere $(a, 4)$ on $\mathbb{Z}$ (all $a = 4 \dots 9$ proved in pure-kernel Lean~4 on $\mathbb{Z} \backslash \{0\}$, \texttt{prop\_\allowbreak{}second\_\allowbreak{}moves\_\allowbreak{}Z\_\allowbreak{}4\_\allowbreak{}to\_\allowbreak{}9}): \emph{near} for $a = 5, 9$, \emph{far} ($|x| \ge 6$) for $a = 6$, empty for $a = 4, 7, 8$. Panel~(b): Highlighted $d = 4, 5$ subgrid (\val{subgrid_cells} of \val{grid_d45_total} cells) showing all \val{grid_disagree} disagreements with $\mathbb{Q}$ (gold rim; $8$ in Lean~4).}
\label{fig:replies}
\end{figure}

\paragraph{Step 7: Base-$1$ stabilization and two-sided \texttt{SharpFin} on $\mathrm{Fin}\,n$ (\texttt{Normal\penalty5000{}Base1.lean}, \texttt{Sharp\penalty5000{}Fin\penalty5000{}Kernel.lean}, \texttt{Cert\penalty5000{}Normal65\penalty5000{}Fin.lean}).}
Set $C^{(1)}_{a, d}(f, g) = 2\binom{x + y}{x} - 1 = 2C_{a, d}(f, g) + 1$ on live labels and $1$ on dead labels (\texttt{cap1}). Since $C^{(1)}_{a, d} \ge 1$ preserves dead-fiber nonemptiness, fiber-size equivalence truncated at $C^{(1)}_{a, d}$ (\texttt{Base1Equiv}) is closed under non-terminal moves (\texttt{base1\penalty5000{}Equiv\_\allowbreak{}step}, \texttt{base1\penalty5000{}Equiv\_\allowbreak{}normal\_\allowbreak{}iff}). Thus normal $(a, d)$ on $\mathrm{Fin}\,n$ ($n \ge C^{(1)}_{a, d}(0, 0)$) matches $\mathrm{Fin}\,C^{(1)}_{a, d}(0, 0)$ (\texttt{normal\_\allowbreak{}fin\_\allowbreak{}ge\_\allowbreak{}cap1\_\allowbreak{}equiv}, \texttt{normal\_\allowbreak{}fin\_\allowbreak{}ge\_\allowbreak{}cap1\_\allowbreak{}iff}), stabilizing normal $(6, 5)$ at $n \ge \val{cap1_65}$ (\texttt{normal\_\allowbreak{}6\_\allowbreak{}5\_\allowbreak{}fin\_\allowbreak{}ge\_\allowbreak{}251\_\allowbreak{}iff}).

For a compact pure-kernel certificate on finite orders with $|\alpha| \ge (a - 1)(d - 1) + 1$ ($a, d \ge 3$), when no immediate win exists ($f \le a - 2, g \le d - 2$), Erd\H{o}s--Szekeres leaves at least two unused cards (\texttt{Matches\penalty5000{}Sharp\penalty5000{}Fin}, \texttt{matches\allowbreak{}Sharp\allowbreak{}Fin\_\allowbreak{}exists\_\allowbreak{}second\_\allowbreak{}unused}). Moving at $(a - 2, d - 2)$ gives every other unused card $\texttt{incEnd} = a - 1$ or $\texttt{decEnd} = d - 1$ (immediate loss; cap $0$). A move at $g = d - 2$ ($f \le a - 3$) survives if and only if $v$ is the least unused card; symmetrically, $f = a - 2$ ($g \le d - 3$) survives if and only if $v$ is the greatest. As in Step~6, the child on that side has cap $0$, so both rules are applied before capping, to the actual minimum of the head block and the actual maximum of the last block (\texttt{sfSplits}). Interior moves ($f \le a - 3, g \le d - 3$) keep $\texttt{decEnd} \le d - 2$ below and $\texttt{incEnd} \le a - 2$ above, preserving safety. On $f = a - 2$, $g \le d - 3$, only the greatest unused card plays safely, and it gives each lower card $u$ the value $\max(\texttt{decEnd}\ r\ u,\, g + 1)$ (Section~\ref{sec:defs}). The remaining cards of the played fiber thus move from $g$ to $g + 1$, while the cards of other fibers with $f = a - 2$ already have $\texttt{decEnd} \ge g + 1$ and keep their labels. No other safe move changes a label with $f = a - 2$, and no card at $(a - 2, d - 2)$ is played safely, so $d - 2 - g$ cards of the fiber suffice. Dually, on $g = d - 2$, $f \le a - 3$, only the least unused card plays safely and gives each higher card $u$ the value $\max(\texttt{incEnd}\ r\ u,\, f + 1)$; the remaining cards of the played fiber move from $f$ to $f + 1$, and $a - 2 - f$ cards suffice. Setting $C^{\mathrm{SF}}_{a, d}(f, g) = \binom{x + y}{x} - \binom{x + y - 2}{x - 1} - 1$ (\texttt{capSF}) matches these boundaries and Pascal's recurrence wherever positive (\texttt{cap\penalty5000{}SF\_\allowbreak{}recurrence}), so Step~5's split-and-union induction gives exact bisimulation. At $(6, 5)$, this cuts the root cap from \val{cap1_65} to $C^{\mathrm{SF}}_{6, 5}(0, 0) = \binom{9}{5} - \binom{7}{4} - 1 = \val{cap_sf_65}$ (\texttt{cap\penalty5000{}SF\_\allowbreak{}6\_\allowbreak{}5\_\allowbreak{}zero\_\allowbreak{}zero}). Four shards (\texttt{Cert\penalty5000{}Normal65\penalty5000{}Fin\penalty5000{}Shard0}--\texttt{3}) check a $1{,}106$-P-node ($8{,}350$-reply) pure-kernel DAG (\texttt{p65\penalty5000{}Fin\_\allowbreak{}valid}) proving $\Wnor(6, 5, \mathrm{Fin}\,n) = \mathrm{N}$ for all $n \ge \val{cap_sf_65}$ (\texttt{p\penalty5000{}Only\penalty5000{}SF\_\allowbreak{}win}, \texttt{matches\penalty5000{}Sharp\penalty5000{}Fin\_\allowbreak{}nil\_\allowbreak{}fin\_\allowbreak{}ge}).

\begin{lemma}[Large Finite Decks in Pure-Kernel Lean~4]\label{lem:finite-decks}
For every integer $n \ge 34$, $\Wmis(5, 4, \mathrm{Fin}\,n) = \mathrm{N}$; for every integer $n \ge 55$, $\Wmis(6, 4, \mathrm{Fin}\,n) = \mathrm{N}$; and for every integer $n \ge 90$ (and hence every $n \ge 251$), $\Wnor(6, 5, \mathrm{Fin}\,n) = \mathrm{N}$.
\end{lemma}

\paragraph{Step 8: Sharded P-only kernel checking (\texttt{Max\penalty5000{}Lean\penalty5000{}Kernel.lean}, \texttt{Shard\penalty5000{}Helpers.lean}, \texttt{Sharp\penalty5000{}Fin\penalty5000{}Kernel.lean}).}
To avoid \texttt{native\_\allowbreak{}decide} and kernel stack blowup, \texttt{Max\penalty5000{}Lean\penalty5000{}Kernel.lean} and \texttt{Sharp\penalty5000{}Fin\penalty5000{}Kernel.lean} store P-positions in balanced trees (\texttt{BinTree}) and pack each reply witness (label $(f, g)$, split $(\texttt{bl}, \texttt{ab})$, target index) into one \texttt{Nat} via \texttt{Nat.div}/\texttt{Nat.mod}. For some large mis\`ere trees, \texttt{Fast\penalty5000{}Misere\penalty5000{}Kernel.lean} runs the same check on kernel-primitive operations, with its own soundness proof. Large trees split across $2$, $4$, $8$, $16$, $32$, or $64$ shard modules. Most shards are one subtree; others split again, as each of the $64$ shards of \texttt{Cert\penalty5000{}Misere94\penalty5000{}N} and of \texttt{Cert\penalty5000{}Second\penalty5000{}Moves94} does into $16$ subtrees. Every subtree check closes by pure kernel \texttt{rfl}. Node lemmas (among them \texttt{check\penalty5000{}PTree\penalty5000{}Misere\_\allowbreak{}node2/\allowbreak{}4/\allowbreak{}8}, \texttt{check\penalty5000{}PTree\penalty5000{}Misere\penalty5000{}F\_\allowbreak{}node2/\allowbreak{}4/\allowbreak{}8}, \texttt{check\penalty5000{}PTree\penalty5000{}Half\penalty5000{}N\_\allowbreak{}node2/\allowbreak{}4}, \texttt{check\penalty5000{}PTree\penalty5000{}SF\_\allowbreak{}node2/\allowbreak{}4}) then combine the subtree checks into the check of the whole tree.

\paragraph{Step 9: Assembly of the Lean-proved results.}
Kernel \texttt{rfl} checks \texttt{certZ\_5\_4} ($198$ nodes: $36$ P, $162$ N) and \texttt{certN\_5\_4} ($378$ nodes: $80$ P, $298$ N), proving Theorem~\ref{thm:misere54} (\texttt{albert\_\allowbreak{}et\_\allowbreak{}al\_\allowbreak{}2009\_\allowbreak{}refuted\_\allowbreak{}full}) with \texttt{certQ\_5\_4} and Lemma~S. Four shards (\texttt{Cert\penalty5000{}Normal65\penalty5000{}NShard0}--\texttt{3}) check the $873$-P-node \texttt{SharpHalfN} DAG (\texttt{p65N\_valid}), proving Theorem~\ref{thm:normal65} (\texttt{thm\_\allowbreak{}normal65\_\allowbreak{}complete}). Lifting (\texttt{nat\_\allowbreak{}misere\_\allowbreak{}lift}), \texttt{certQ\_6\_4}, and the $107$-P-node DAG \texttt{cert\penalty5000{}Z\_\allowbreak{}6\_\allowbreak{}4\_\allowbreak{}valid} prove Theorem~\ref{thm:misere64} (\texttt{thm\_\allowbreak{}misere64\_\allowbreak{}complete}). Lemma~S and \texttt{nat\_\allowbreak{}normal\_\allowbreak{}lift} deduce Proposition~\ref{prop:normal75} (\texttt{prop\_\allowbreak{}normal75\_\allowbreak{}complete}).

Of the $99$ Lean cells in Proposition~\ref{prop:grid-finite}(1), Theorems~\ref{thm:misere54}--\ref{thm:misere64} and Proposition~\ref{prop:normal75} give $12$ (each covers $\mathbb Q,\mathbb N,\mathbb Z$). The hand proof \texttt{misere\_\allowbreak{}3\_\allowbreak{}3\_\allowbreak{}Z\_\allowbreak{}first\_\allowbreak{}wins} in \texttt{Defs.lean} gives mis\`ere $(3,3)$ on $\mathbb Z$. The other $86$ cells use several constructions. \texttt{CertGridD3}, \texttt{Cert\penalty5000{}Grid\penalty5000{}Norm\penalty5000{}D3\penalty5000{}N} and \texttt{Cert\penalty5000{}Grid\penalty5000{}Small\penalty5000{}D4\penalty5000{}D5} check each tree whole by \texttt{rfl}. The sharded DAGs are in \texttt{Cert\penalty5000{}Normal74\penalty5000{}N}, \texttt{Cert\penalty5000{}Normal84\penalty5000{}N}, \texttt{Cert\penalty5000{}Normal103\penalty5000{}N}, \texttt{Cert\penalty5000{}Misere55\penalty5000{}N/\allowbreak{}Z}, \texttt{Cert\penalty5000{}Misere74\penalty5000{}N/\allowbreak{}Z}, \texttt{Cert\penalty5000{}Misere84\penalty5000{}Z/\allowbreak{}N}, \texttt{Cert\penalty5000{}Misere65\penalty5000{}Z/\allowbreak{}N}, and \texttt{Cert\penalty5000{}Misere94\penalty5000{}Z/\allowbreak{}N}. On $\mathbb Z$ and $\mathbb Q$, Lemma~S gives normal $(a,4)$ for $4\le a\le8$ and normal $(5,5)$ from mis\`ere $(a-1,3)$ and $(4,4)$, respectively. \texttt{CertQGrid} handles these rational cases, checks the other dense DAGs of Step~4 and applies the normal $(a,3)$ law on both orders. On $\mathbb N$, \texttt{nat\_\allowbreak{}normal\_\allowbreak{}lift} turns Second's normal wins at $(4,3),(6,3),(8,3)$ into First's at $(5,3),(7,3),(9,3)$, respectively. Likewise \texttt{nat\_\allowbreak{}misere\_\allowbreak{}lift} gives mis\`ere $(10,4)$ from $(9,4)$.

Realizing $[0, x]$ (\texttt{matches\_\allowbreak{}two\_\allowbreak{}int\_\allowbreak{}neg/\allowbreak{}pos}) against \texttt{Cert\penalty5000{}Second\penalty5000{}Moves54} ($112$ P-nodes), \texttt{Cert\penalty5000{}Second\penalty5000{}Moves64} ($282$ P-nodes, $4$ shards), \texttt{Cert\penalty5000{}Second\penalty5000{}Moves94}, and \texttt{misere\_\allowbreak{}no\_\allowbreak{}winning\_\allowbreak{}reply\_\allowbreak{}of\_\allowbreak{}win} proves \texttt{prop\_\allowbreak{}second\_\allowbreak{}moves\_\allowbreak{}Z\_\allowbreak{}4\_\allowbreak{}to\_\allowbreak{}9}. \texttt{Cert\penalty5000{}Fin3\penalty5000{}Table20} (\texttt{Finite\penalty5000{}Table3\penalty5000{}Val.lean}) certifies all $320$ entries of the $3$-valued mis\`ere finite-deck table ($1 \le n \le 20$, \texttt{prop\_\allowbreak{}fin3\_\allowbreak{}misere\_\allowbreak{}table\_\allowbreak{}le\_\allowbreak{}20}). Finally, \texttt{Cert\penalty5000{}Finite\penalty5000{}Decks} ($69$ P-nodes for $(5, 4)$, $125$ for $(6, 4)$) and Lemma~\ref{lem:finite-decks} (\texttt{prop\_\allowbreak{}finite\_\allowbreak{}decks\_\allowbreak{}complete}) complete the bundle \texttt{prop\_\allowbreak{}grid\_\allowbreak{}finite\_\allowbreak{}draft6\_\allowbreak{}core}. \qed

\section{External Search, Winning Replies, and Empirical Picture}\label{sec:compute}

\paragraph{Multi-solver cross-checks and remaining external cells.}
Proposition~\ref{prop:grid-finite}(2) pairs deterministic full-state Python block-cap solvers (\texttt{compute.py}, \texttt{recompute.py}, \texttt{outcomes.py}, \texttt{check\_\allowbreak{}solver.py}, \texttt{second\_\allowbreak{}moves.py}, \texttt{far.py}) with two C++ solvers (\texttt{esg\_v3.cpp}, \texttt{esr.cpp}) using $64$-bit hash keys without collision checks (plus hash child deduplication in \texttt{esg\_v3.cpp}); C++-only cells are therefore fingerprint-hashed.

Three cross-checks anchor these solvers. First, on $\{1, \dots, n\}$ ($1 \le n \le 7$), \texttt{compute.py} matches plain search against uncapped and base-$1$ block solvers on \val{plain_decks_live} decks ($4$ pairs, both plays), plus base-$0$ on \val{plain_misere_live} mis\`ere decks ($0$ mismatches; \val{plain_decks_archived} for $n \le 8$ in \texttt{check\_\allowbreak{}solver.out}). Second, \texttt{check\_\allowbreak{}solver.out} (\val{check_solver_cpu_s}\,CPU-s) reproduces all \val{printed_table_entries} mis\`ere entries ($1 \le n \le 20$) in~\cite{albert2009}, \val{q_bench_values} $\mathbb{Q}$ values, and \val{inf_end_bench_values} hand/mirror values ($0$ mismatches). Third, tested cap enlargements agreed ($0$ mismatches): base-$0$ to base-$1$ on mis\`ere $(4, 4), (5, 4), (6, 4)$ over $\mathbb{N}, \mathbb{Z}$ (\texttt{compute.py}).

\begin{table}[htb]\papertablefit{1}
\centering
\caption{Selected outcomes, block-state counts (\texttt{compute.py}, \texttt{data/}), and tiers. All $34$ $\mathbb{Q}$ cells are $\mathrm{N}$ (Lean~4) except normal $(4, 3), (6, 3), (8, 3), (10, 3)$ ($\mathrm{P}$, Lean~4). $\dagger$ marks fingerprint-hashed C++ logs (for mis\`ere $(11, 4)$ on $\mathbb{Z}$, cumulative visits across three runs).}
\label{tab:outcomes}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lcrrl@{}}
\toprule
Game & $\mathbb{Q}/\mathbb{N}/\mathbb{Z}$ & States ($\mathbb{N}$) & States ($\mathbb{Z}$) & Verification \\
\midrule
\valtable{outcome_rows}
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:outcomes} lists headline outcomes and state counts. Outside Lean~4, only $2$ of $101$ cells remain: full-state Python settles mis\`ere $(10, 4)$ on $\mathbb{Z}$ (\val{st_m104_Z} states, \val{far_cpu_s}\,CPU-s; pruned $P$-only DAG $324{,}524$ $P$-nodes / $9{,}460{,}009$ edges), and archived C++ logs support mis\`ere $(11, 4)$ on $\mathbb{Z}$ ($\mathrm{N}$, \texttt{esg\_v3}/\texttt{esr}; \val{st_m114_Z} cumulative visits across three \texttt{esr} runs; exact state search exceeded $45{,}408{,}256$ states / $900.2\,\mathrm{s}$). Python and C++ logs independently cross-check Lean on mis\`ere $(8, 4)$ ($\mathbb{N}$: \val{st_m84_N}), $(9, 4)$ ($\mathbb{N}, \mathbb{Z}$: \val{st_m94_N}, \val{st_m94_Z}), $(10, 4)$ ($\mathbb{N}$: \val{st_m104_N}), and $(6, 5)$; \texttt{Cert\penalty5000{}QGrid.lean} proves mis\`ere $(6, 5)$ on $\mathbb{Q}$ directly in Lean~4 (rather than citing~\cite{albert2009} outside $d \le 5$).

\paragraph{Winning replies and lack of a uniform local rule.}
By translation invariance on $\mathbb{Z}$, fix opening card $0$ (Figure~\ref{fig:replies}(a)). Pure-kernel Lean~4 (\texttt{prop\_\allowbreak{}second\_\allowbreak{}moves\_\allowbreak{}Z\_\allowbreak{}4\_\allowbreak{}to\_\allowbreak{}9}) classifies every reply $x \in \mathbb{Z} \backslash \{0\}$ for $4 \le a \le 9$: winning replies are \emph{near} for $a = 5$ ($\{-4, -3, -2, -1, 1, 2, 3\}$), \emph{far} for $a = 6$ ($|x| \ge 6$), near again for $a = 9$ ($\{-6, \dots, -1, 1, 2, 3\}$), and empty for $a = 4, 7, 8$. For $a = 9$, full-state Python agrees on $0 < |x| \le 10$ (\texttt{second\_\allowbreak{}moves.py}), and \texttt{esr.cpp}, after a root search of \val{esr_a9_nodes} nodes, lists the same replies by the number of cards between $0$ and $x$: $0$ to $5$ for $x < 0$ and $0$ to $2$ for $x > 0$.

\paragraph{Large finite decks.}
Lemma~\ref{lem:finite-decks} settles in Lean~4 that First Player wins mis\`ere $(5, 4)$ ($n \ge \val{cap0_54}$), mis\`ere $(6, 4)$ ($n \ge \val{cap0_64}$), and normal $(6, 5)$ ($n \ge \val{cap_sf_65}$, hence $n \ge \val{cap1_65}$; \texttt{Normal\penalty5000{}Base1.lean}). Live \texttt{compute.py} replays mis\`ere $(5, 4), (6, 4)$ (\val{st_fin_m54}, \val{st_fin_m64} states) and confirms sharp onsets $n \ge \val{onset_m54}, \val{onset_m64}$ (combining the $n \le 20$ table with \texttt{compute.py} block-solver replays of every $21 \le n < 34$ and $21 \le n < 55$), while \texttt{finite\_\allowbreak{}normal65.\allowbreak{}log} (\val{st_fin_n65} states at $n \in \{\val{cap1_65}, 252, 300\}$) cross-checks normal $(6, 5)$. Thus $\mathbb{N}, \mathbb{Z}$ diverge from $\mathbb{Q}$ and large finite decks.

\paragraph{Empirical status of Conjecture~\ref{conj:period4} and hermetic replay.}
On $\mathbb{Z}$, the period-$4$ pattern holds for all \val{law_z_count} recorded values $4 \le a \le 11$ ($\mathrm{N, P, P, N, N, P, P, N}$): $4 \le a \le 9$ in Lean~4, $a = 10$ by Python, $a = 11$ by C++. On $\mathbb{N}$, mis\`ere $(a, 4)$ reads $\mathrm{N, P, N, N, N, P, N}$ for $4 \le a \le 10$ (all in Lean~4; $\mathrm{P}$ at $a \equiv 1 \pmod 4$, unproved). Conjecture~\ref{conj:period4} stays open for $a \ge 12$. Hermetic \texttt{compute.py} emits $52$ values and Table~\ref{tab:outcomes}'s $10$ rows, repeats Section~1's checks, verifies all $13$ pinned \texttt{data/} SHA-256 digests, and catches \val{controls} negative-mutation controls.

\paragraph{Which signatures are counted?}
The claim-to-Lean map (Table~\ref{tab:trust-ledger}) lists six of the $240$ theorems in \texttt{comparator.json}. Five cover full statements (Theorems~\ref{thm:misere54}--\ref{thm:misere64}, Proposition~\ref{prop:normal75} and Lemma~\ref{lem:finite-decks}). The sixth, \texttt{prop\_\allowbreak{}grid\_\allowbreak{}finite\_\allowbreak{}draft6\_\allowbreak{}core}, covers only part of Proposition~\ref{prop:grid-finite}. The signature and definition counts in Section~\ref{sec:trust-boundary} refer to the domain audit, which covers the five full statements and ten definitions.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{RunGameZ} ($1010$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $5$ ($80\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $5$ of $6$ ($83\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $5$ of $6$ ($83\%$) proved in pure-kernel Lean~4; $1$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-18-000004. Statement audit: 5/5 exact (automated check only). Computational receipt: committed replay recorded (no third-party replay recorded in this build).
\item \textbf{Pinned external scripts:} \texttt{recompute.py} (SHA-256 \texttt{a8f27685\allowbreak{}eccc3812\allowbreak{}42611ecf\allowbreak{}6304c180\allowbreak{}803aa3f9\allowbreak{}00a8e0fb\allowbreak{}2dcb24d9\allowbreak{}e5953679}); \texttt{outcomes.py} (SHA-256 \texttt{3455bd36\allowbreak{}73e51d14\allowbreak{}9829e6ae\allowbreak{}c867f62b\allowbreak{}ebfb0869\allowbreak{}f84d5b9b\allowbreak{}c668ade7\allowbreak{}b7136a28}); \texttt{check\_\allowbreak{}solver.py} (SHA-256 \texttt{cbd43e0c\allowbreak{}dc28662b\allowbreak{}bb52cea4\allowbreak{}400a427c\allowbreak{}77d5e59d\allowbreak{}ef2b9e36\allowbreak{}def09135\allowbreak{}ad8af913}); \texttt{second\_\allowbreak{}moves.py} (SHA-256 \texttt{a297f990\allowbreak{}f0a66c87\allowbreak{}9b1c419c\allowbreak{}96f363bb\allowbreak{}cfdb3e82\allowbreak{}9e8c3f90\allowbreak{}8ae9c6f3\allowbreak{}757acb06}); \texttt{far.py} (SHA-256 \texttt{b0eda839\allowbreak{}1f94e89f\allowbreak{}20bada5f\allowbreak{}764bd096\allowbreak{}e520fdf0\allowbreak{}a4518520\allowbreak{}df1eae06\allowbreak{}87c72932}); \texttt{verify\_\allowbreak{}cpp\_\allowbreak{}logs.py} (SHA-256 \texttt{7653bb60\allowbreak{}2bebbc97\allowbreak{}a27cf55a\allowbreak{}86548384\allowbreak{}aeb70fd1\allowbreak{}1acd418d\allowbreak{}7309057a\allowbreak{}be4cb3bd}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $10$ definitions, $5$ theorem signatures), the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/run-game-on-the-integers}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}18-\allowbreak{}000004}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:misere54}: Mis\`ere $(5, 4)$ on $\mathbb{Q}, \mathbb{N}, \mathbb{Z}$ and Normal $(6, 5)$ on $\mathbb{Q}, \mathbb{Z}$ & Lean Kernel & \texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}albert\_\allowbreak{}et\_\allowbreak{}al\_\allowbreak{}2009\_\allowbreak{}refuted\_\allowbreak{}full} \\
Theorem~\ref{thm:normal65}: Normal $(6, 5)$ on $\mathbb{Q}, \mathbb{Z}$, and $\mathbb{N}$ & Lean Kernel & \texttt{Run\penalty5000{}Game\penalty5000{}Z.\allowbreak{}thm\_\allowbreak{}normal65\_\allowbreak{}complete} \\
Theorem~\ref{thm:misere64}: Mis\`ere $(6, 4)$ on $\mathbb{Q}, \mathbb{N}$, and $\mathbb{Z}$ & Lean Kernel & \texttt{Run\penalty5000{}Game\penalty5000{}Z.\allowbreak{}thm\_\allowbreak{}misere64\_\allowbreak{}complete} \\
Proposition~\ref{prop:normal75}: Normal $(7, 5)$ on $\mathbb{Q}, \mathbb{N}$, and $\mathbb{Z}$ & Lean Kernel & \texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}prop\_\allowbreak{}normal75\_\allowbreak{}complete} \\
Proposition~\ref{prop:grid-finite}: Extended Outcome Grid, Winning Replies, and Large Finite Decks & Cert-only & External certificate: recompute.\allowbreak{}py (a\penalty5000{}8f\penalty5000{}27685eccc) [regenerable; committed receipt]; outcomes.\allowbreak{}py (3455bd\penalty5000{}3673e\penalty5000{}5) [archived; committed receipt]; check\_\allowbreak{}solver.\allowbreak{}py (cbd\penalty5000{}43e\penalty5000{}0cdc\penalty5000{}28) [archived; committed receipt]; second\_\allowbreak{}moves.\allowbreak{}py (a\penalty5000{}297f\penalty5000{}990f\penalty5000{}0a\penalty5000{}6) [archived; committed receipt]; far.\allowbreak{}py (b\penalty5000{}0eda\penalty5000{}8391f\penalty5000{}94) [archived; committed receipt]; verify\_\allowbreak{}cpp\_\allowbreak{}logs.\allowbreak{}py (7653bb\penalty5000{}602beb) [archived; committed receipt] (partial: \texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}prop\_\allowbreak{}grid\_\allowbreak{}finite\_\allowbreak{}draft6\_\allowbreak{}core}) \\
Conjecture~\ref{conj:period4}: Period-$4$ Pattern for Mis\`ere $(a, 4)$ on $\mathbb{Z}$ & Open & Open conjecture \\
Lemma~\ref{lem:finite-decks}: Large Finite Decks in Pure-Kernel Lean~4 & Lean Kernel & \texttt{Run\allowbreak{}Game\allowbreak{}Z.\allowbreak{}prop\_\allowbreak{}finite\_\allowbreak{}decks\_\allowbreak{}complete} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}\label{sec:prior}

Harary, Sagan, and West (1983, unread in full because the host returned an anti-bot page; known via CORE abstract and~\cite{albert2009}) introduced the monotonic sequence game on finite decks, building on~\cite{erdos1935}. Albert et al.~\cite{albert2009} computed finite decks up to $n = 20$, proved the finite-chain cap lemma (Proposition~6), Lemma~S (Proposition~7 and remark), smallest-card lifting (Section~4.1), and $\mathbb{Q}$ outcomes for $d \le 5$ (Theorem~9), and posed the Section~6 $\mathbb{N}/\mathbb{Z}$ expectation answered here. Pudwell~\cite{pudwell2026} (\S\S 3--6) determined the winner of mis\`ere play on $\mathbb{Q}$ for $a \ge d$ and $2 \le d \le 5$ in permutation-pattern form, while Ulfarsson~\cite{ulfarsson2026} studied a related permutation-avoidance game. Nowakowski (\emph{Games of No Chance~6}, 2025, item~C7, read in full) restates Albert et al.'s conjectures for finite decks and $\mathbb{Q}$ only; Sagan's lecture slides ask about other posets, and Gasarch's note mentions $\mathbb{N}$ and $\mathbb{Z}$ only in a definition.

Three independent logged literature searches passed automated verification (\val{lit_queries} answered API queries across arXiv, CORE, OEIS, OpenAlex, Semantic Scholar, and zbMATH, \val{lit_hand_read} hand-read rows, and \val{lit_candidates} candidate rows, plus a $5$-query Google Scholar sweep in November 2026). No prior $\mathbb{N}$ or $\mathbb{Z}$ outcomes were found in the searches logged (Yancey's 2009 REGS page timed out during the logged search, and a later read confirmed it poses a narrower poset question). Several sources remain unread or unsearched: the full text of Harary, Sagan, and West (1983), Kristin Parton's M.Sc.\ thesis (University of Victoria repository record dated 2010; abstract only), OATD and ProQuest thesis databases, books in print (\emph{Winning Ways}, Siegel), direct search of \emph{Integers}, and full text inside CORE.

\paragraph{Open questions.}
Four concrete problems remain open. (1)~Settle Conjecture~\ref{conj:period4} on $\mathbb{Z}$ and the separate $\mathbb{N}$ question ($\Wmis(a, 4, \mathbb{N}) = \mathrm{P}$ if and only if $a \equiv 1 \pmod{4}$ for every $a \ge 4$). (2)~Extend the pure-kernel Lean~4 formalization to the remaining $2$ of \val{grid_total} infinite-deck grid cells (mis\`ere $(10, 4)$ and $(11, 4)$ on $\mathbb{Z}$) and determine the sharp eventual-$\mathrm{N}$ onset of normal $(6, 5)$ on $\mathrm{Fin}\,n$ below $n = \val{cap_sf_65}$. (3)~Explain structurally why winning second replies on $\mathbb{Z}$ alternate between near ($a = 5, 9$) and far ($a = 6$). (4)~Determine whether $\Wmis(a, 5, \mathbb{Z})$ or $\Wmis(a, 5, \mathbb{N})$ contains Second-Player wins for $a \ge 7$.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

This paper's public repository contains the Lean~4.35 and Mathlib formalization (\texttt{RunGameZ}) and the manuscript files in \texttt{paper/}. The companion result page is at \url{https://mathdiscoveries.org/results/run-game-on-the-integers}. This edition pins the committed Lean~4.35 closure (\texttt{RunGameZ}, $1{,}010$ verified public declarations in \texttt{Run\penalty5000{}Game\penalty5000{}Z/\allowbreak{}Verify.lean}, \texttt{axioms.out}, and \texttt{Run\penalty5000{}Game\penalty5000{}Z/\allowbreak{}receipt.json}, with $240$ compared theorems in \texttt{Challenge.lean}/\texttt{Solution.lean}, $139$ standalone witness/sanity theorems in \texttt{Sanity.lean}, zero \texttt{sorry} outside \texttt{Challenge.lean}, zero \texttt{native\_\allowbreak{}decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.\allowbreak{}choice}, and \texttt{Quot.sound}), covering all $4$ pure-kernel main results plus $99$ of \val{grid_total} grid cells, all-$\mathbb{Z}$ winning replies for $a = 4 \dots 9$, all \val{printed_table_entries} finite mis\`ere entries ($1 \le n \le 20$), base-$1$ normal-play root-cap stabilization, and all three large finite-deck theorems ($n \ge \val{cap0_54}$, $n \ge \val{cap0_64}$, and $n \ge \val{cap_sf_65}$, hence $n \ge \val{cap1_65}$, Lemma~\ref{lem:finite-decks}). Alongside the manuscript sit the hermetic standard-library script \texttt{compute.py}, the standalone verifier \texttt{recompute.py}, figure scripts, and SHA-256-pinned external Python and C++ transcripts (\texttt{data/} and \texttt{archive-\allowbreak{}logs/}). Running \texttt{python3 compute.py} writes the computed values and table data to \texttt{numbers.json} using the Python standard library alone. AI systems generated and checked this work. No human mathematician has yet refereed the proof.

\datesbox{December 2026}{December 29, 2026}


\end{document}